\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=24mm,bottom=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mahler measures of permissible polynomials and quadratic Dirichlet L-values},pdfauthor={Huimin Zheng},pdfsubject={HMR Conjecture 2.5, proof draft}}
\pdftrailerid{}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}

\newcommand{\C}{\mathbf{C}}
\newcommand{\T}{\mathbf{T}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\wedgeof}{\wedge}
\newcommand{\mm}{\mathrm{m}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\ac}{\operatorname{ac}}

\begin{document}
\begin{center}
{\Large\bfseries Mahler measures of permissible polynomials\\[3pt]
and quadratic Dirichlet \(\boldsymbol{L}\)-values\par}
\medskip
{\large Huimin Zheng\par}
\smallskip
{\small Proof draft \quad 1 January 2027}
\end{center}
\begin{abstract}
We give a candidate proof of Conjecture 2.5 of Hokken, Mehrabdollahei and Ringeling. For a permissible polynomial, its logarithmic Mahler measure lies in the rational span of the values $L'(\chi_F,-1)$ for the prescribed imaginary quadratic fields $F$. We use simultaneous inversion to treat the genus-one case and determine the boundary of the Jensen chain on the normalization. Only odd-order zeros of type $\mathrm{II}^+$ contribute to the endpoint formula. Decomposing the endpoint classes in the rational Bloch group avoids any assumption of linear independence of special values. We illustrate the chain calculation at conductor $43$.
\end{abstract}

\section{The question}

For an integral polynomial $P$ in two variables we use the logarithmic
Mahler measure
\begin{equation}\label{eq:mahler}
  \mm(P)=\frac{1}{(2\pi)^2}\int_0^{2\pi}\!\!\int_0^{2\pi}
  \log\bigl|P(e^{i\theta_1},e^{i\theta_2})\bigr|\,
  \dd\theta_1\,\dd\theta_2
\end{equation}

Hokken, Mehrabdollahei and Ringeling (HMR) singled out a family of polynomials
that are quadratic and reciprocal in $y$. They predicted which quadratic
Dirichlet derivatives can occur in a rational expression for $\mm(P)$
\cite[Definition~2.4 and Conjecture~2.5]{HMR}. Their prescription depends on
the number fields attached to certain zeros of the discriminant on the unit
circle. Even for a singular point with rational plane coordinates, the two
points above it on the normalization can require a quadratic field.
The example in the appendix illustrates this distinction.

We follow the strategy proposed in \cite[Remark~2.15]{HMR}, using the
triangulation and dilogarithm method of Boyd and Rodriguez-Villegas
\cite[\S\S1--2]{BRV}. The first step is to show that the coordinate
symbol vanishes rationally. For a curve of genus one we pass to the
quotient by simultaneous inversion. We then follow the root of modulus
greater than one through all exceptional fibers. At a zero of the square
factor of the discriminant, the order of vanishing decides whether this
root changes sheets. At a ramification point, the chain may have a boundary
but the primitive takes the value zero.

The final step addresses a question raised in \cite[Remark~2.6]{HMR}.
Different quadratic fields may occur in a single endpoint field. We project
the Bloch classes onto rational characters before taking a real regulator.
This determines a span without requiring uniqueness of the coefficients.
The calculation of exact coefficients for eight specified examples is
the subject of a separate manuscript \cite{eight}.

\section{Permissible polynomials and statement of the general theorem}
\label{sec:statement}

\subsection{Conventions}

All $K$-theoretic and exterior-square computations are rationalized
(tensored with $\Q$) unless an integral group is explicitly indicated.
For an odd primitive quadratic Dirichlet character $\chi_{-f}$ of
conductor $f$ we write $d_f=L'(\chi_{-f},-1)$. The functional equation
gives
\begin{equation}\label{eq:fe-dirichlet}
  d_f=\frac{f^{3/2}}{4\pi}\,L(\chi_{-f},2),
\end{equation}
which fixes the normalization used below. Write $\T=\{z\in\C:|z|=1\}$.

\begin{definition}[HMR {\cite[Definition~2.4]{HMR}}]\label{def:perm}
A polynomial $P(x,y)=a(x)(y^2+1)+b(x)y\in\Z[x,y]$ is
\emph{permissible} if, with
\begin{equation}\label{eq:disc-factor}
  \Delta(x)=b(x)^2-4a(x)^2=g(x)h(x)^2,\qquad
  g,h\in\Z[x],\quad g\ \text{squarefree},
\end{equation}
the following seven conditions hold.
\begin{enumerate}[label=(H\arabic*),leftmargin=3em]
\item\label{H1} For some integer $\ell\geq1$, $a$ and $b$ are
  $2\ell$-shifted reciprocal:
  $x^{2\ell}a(1/x)=a(x)$ and $x^{2\ell}b(1/x)=b(x)$.
\item\label{H2} $a$ is a product of cyclotomic polynomials times a
  power of $x$.
\item\label{H3} If $\deg b\geq\deg a$ then the leading coefficient of
  $b$ is $1$ or $2$; if $\deg b>\deg a$ it is $1$.
\item\label{H4} $\gcd(a,b)=1$ and $\gcd(g,h)=1$.
\item\label{H5} $\deg g\leq4$.
\item\label{H6} If $\deg g\geq3$, then $h(1)=0$ or $h(-1)=0$, and
  every zero of $h$ on the unit circle has order at most one.
\item\label{H7} At every zero $\alpha$ of $h$ on the unit circle
  $\T$ that has odd order and type~$\mathrm{II}^+$, there exists a
  multiquadratic extension $K_\alpha/\Q$ (finite Galois with elementary
  abelian $2$-group Galois group) containing $\alpha$ and
  $\sqrt{g(\alpha)}$.
\end{enumerate}
\end{definition}

We recall HMR's type classification. With $\ell$ as in \ref{H1}, set
\begin{equation}\label{eq:d-normalized}
  d(\theta)=e^{-2i\ell\theta}\Delta(e^{i\theta}).
\end{equation}
By \ref{H1}, $d$ is real valued and real analytic on $\T$; its zeros
are isolated. An isolated zero $\alpha=e^{i\theta_0}$ of $d$ on $\T$
is of \emph{type~I} if $d$ changes sign at $\theta_0$, of
\emph{type~II$^+$} if $d>0$ on both punctured sides, and of
\emph{type~II$^-$} if $d<0$ on both punctured sides. Since the zeros of
$d$ on $\T$ are exactly those of $g$ (simple, giving sign changes,
hence type~I) and those of $h$ (even order in $d$, hence type~II), the
types of Definition~\ref{def:perm} refer to the corresponding zeros of
$h$.

\begin{definition}\label{def:S}
Let $S$ be the finite set of zeros of $h$ on $\T$ of odd order and
type~$\mathrm{II}^+$. For each $\alpha\in S$ fix one field $K_\alpha$
as in \ref{H7}, and let $\mathcal{F}$ be the collection, without
repetition, of the imaginary quadratic subfields of all $K_\alpha$,
$\alpha\in S$. Write $\chi_F$ for the primitive quadratic Dirichlet
character attached to $F$, and $d_F=L'(\chi_F,-1)$.
\end{definition}

\begin{remark}\label{rem:index-set}
Condition~\ref{H7} assigns a field $K_\alpha$ only at \emph{odd-order}
type-II$^+$ zeros, whereas the displayed union defining
``$(f_1,\dots,f_s)$-permissible'' in \cite[Definition~2.4]{HMR} does
not repeat the word ``odd''. Our theorem makes the index set explicit:
among zeros of $h$, only those of odd order and type~II$^+$ contribute to the boundary
(Theorem~\ref{thm:chain}), so no field hypothesis is needed or used at
even-order zeros. If the union in \cite{HMR} is read as also containing
fields assigned at even zeros, our conclusion is a fortiori valid for
that larger collection (the extra coefficients may be taken to be $0$).
\end{remark}

\begin{theorem}[HMR Conjecture 2.5]\label{thm:A}
Let $P$ be permissible, and let $\mathcal{F}$ be as in
Definition~\textup{\ref{def:S}}. Then
\begin{equation}\label{eq:thmA}
  \mm(P)\ \in\ \sum_{F\in\mathcal{F}} \Q\cdot L'(\chi_F,-1),
\end{equation}
where the empty sum is $\{0\}$.
\end{theorem}

The proof occupies Sections~\ref{sec:K2}--\ref{sec:descent}. For
orientation we record the role of each condition: \ref{H1} gives the
real normalization \eqref{eq:d-normalized} and the simultaneous
involution $\sigma$ of \eqref{eq:sigma}; \ref{H2} and \ref{H3} give
torsion tame symbols, and \ref{H2} also gives $\mm(a)=0$; \ref{H4}
separates poles, nodes and simple branch points on the normalization;
\ref{H5} bounds the genus by one when $g$ is nonconstant; \ref{H6}
provides fixed points of $\sigma$ in genus one; \ref{H7} supplies the
arithmetic fields of the surviving endpoints.

We also record the standard inputs used throughout, in the exact forms
needed.\footnote{Precise locations: \ref{K1}, \ref{K2}, \ref{K4},
\ref{K5} in Weibel, Chapter~III \cite{WeibelIII}; \ref{K3} is Weibel
IV.1.18 \cite{WeibelIV}; \ref{B1} follows from Weibel VI.5.2--VI.5.3
\cite{WeibelVI}; \ref{B2} and the rank-one regulator formula underlying
\ref{B3} are Theorems~B and~A of \cite[Section~4]{BRV}. More granular
 For the $K_2$ statements see
\cite[III.6.1, 6.5.2--3, 6.1.3, 5.6.2--3 and 6.3.1]{WeibelIII}.}

\begin{enumerate}[label=\textbf{K\arabic*.},leftmargin=3em]
\item\label{K1} \emph{Matsumoto's presentation.} $K_2$ of a field is
  generated by symbols $\{u,v\}$ subject to bilinearity and the
  Steinberg relations; after rationalization this yields the
  exterior-square presentation
  $K_2(k)\otimes\Q\simeq
   \bigwedge\nolimits^2_\Q(k^*\otimes\Q)/\langle u\wedgeof(1-u)\rangle$.
\item\label{K2} \emph{Rational function fields.} For any field $k$,
  the common kernel of the tame symbols at all finite closed points of
  $\PP^1_k$ is the image of $K_2(k)$; constant symbols also have
  trivial tame symbol at infinity.
\item\label{K3} \emph{Borel's theorem in degree $2$.}
  $K_2(k)\otimes\Q=0$ for every number field $k$.
\item\label{K4} \emph{Restriction and transfer.} For every finite
  extension $k'/k$ used below, $\ker\bigl(K_2(k)\to K_2(k')\bigr)$ is
  torsion.
  Transfer is additive; for a quadratic Galois extension $E/F$ one has
  $\res\circ N_{E/F}(z)=z+\sigma z$.
\item\label{K5} \emph{Tame symbols under extension.} Under an
  extension of discretely valued fields of ramification index $e$, the
  tame symbol of a restricted symbol is the restricted tame symbol
  raised to the $e$-th power.
\end{enumerate}
\begin{enumerate}[label=\textbf{B\arabic*.},leftmargin=3em]
\item\label{B1} \emph{Rank of the Bloch group.} For a number field $k$,
  $\dim_\Q B(k)_\Q=r_2(k)$, the number of complex places. In
  particular $B(\Q)_\Q=0$ and $B(F)_\Q=0$ for $F$ real quadratic.
\item\label{B2} \emph{Galois descent.} For a finite Galois extension
  $L/k$, restriction identifies $B(k)_\Q$ with
  $B(L)_\Q^{\Gal(L/k)}$.
\item\label{B3} \emph{Rank-one regulator.} For $F$ imaginary quadratic,
  the image of $B(F)_\Q$ under the Bloch--Wigner regulator is the
  rational line $\Q\cdot\pi\,L'(\chi_F,-1)$.
\end{enumerate}

Here $B(k)_\Q$ denotes the rational Bloch group: the kernel of
$\delta[z]=z\wedgeof(1-z)$ on the rational pre-Bloch group generated by
$[z]$, $z\in k\setminus\{0,1\}$, modulo the five-term relations. The
Bloch--Wigner function $D$ induces a real-valued regulator at each
complex embedding and extends continuously to $\PP^1(\C)$ with
$D(0)=D(1)=D(\infty)=0$. The $\pi$-factor in \ref{B3} is reconciled
via \eqref{eq:fe-dirichlet} (see \eqref{eq:BRV-line} below). A rational
Bloch cycle may be multiplied by a suitable integer to clear its denominators. Its remaining integral boundary is torsion.
Multiplying once more kills that boundary, so the integral formulation
of \ref{B3} suffices.

\section{Unramified \texorpdfstring{$K_2$}{K2} and the reciprocal quotient}
\label{sec:K2}

\subsection{Normalization}
\label{subsec:normalization}

Let $P$ be permissible. First, $\Delta$ is not identically zero:
otherwise $b=\pm2a$, and \ref{H4} forces $a$ to be a nonzero constant,
contradicting the positive shifted reciprocity of \ref{H1}. The
polynomial $P$ is reduced, and \ref{H4} excludes vertical components.
If $g$ is nonconstant it is not a square even in $\C(x)$, so $P$ is
geometrically irreducible. Its smooth projective normalization $X$ has
function field
\begin{equation}\label{eq:normalization}
  \Q(X)=\Q(x,w),\qquad w^2=g(x),\qquad
  y=\frac{-b(x)+h(x)\,w}{2a(x)}.
\end{equation}
Conversely $w=(2a(x)y+b(x))/h(x)$ on a dense open set, so these are
inverse rational maps. For $\deg g\in\{1,2\}$ the genus of $X$ is $0$;
for $\deg g\in\{3,4\}$ it is $1$. The case of constant $g$ is treated
in \S\ref{subsec:constant-g} below.

Write $\xi=\{x,y\}\in K_2(\Q(X))$, interpreting $\Q(X)$ component by component in the split case. We show that $\xi$ is unramified
rationally: its tame symbol at every closed point of $X$ is torsion.

\subsection{Torsion tame symbols}
\label{subsec:tame}

Let $\mathfrak{p}$ be a closed point of $X$ (all points, including
those above $x=0$ and $x=\infty$, and on both components when $g$ is
constant).

\emph{Zeros of $a$.} At a finite nonzero root $\alpha$ of $a$,
\ref{H4} gives $b(\alpha)\neq0$, and $P=0$ has two local normalized
branches over $\alpha$, one with $y=0$ and one with $y=\infty$. Since
$x$ is a unit at $\mathfrak{p}$, the tame symbol of $\{x,y\}$ is a
power of $\alpha$, which is a root of unity by \ref{H2}.

\emph{Generic finite points.} At every other finite nonzero $x$-value,
both $x$ and $y$ are units, so the tame symbol is trivial.

\emph{Points above $x=0$.} The cases are exhaustive. If $a(0)\neq0$
and $b(0)=0$, then $y$ specializes to $\pm i$, a torsion unit. If
$a(0)b(0)\neq0$, reciprocity \ref{H1} gives $\deg a=\deg b=2\ell$;
then \ref{H2} gives $a(0)=\pm1$ and \ref{H3} gives $b(0)\in\{1,2\}$,
so the roots of $y^2+(b(0)/a(0))y+1$ are roots of unity, and $y$ is a
unit with torsion residue even at possibly ramified points. If
$A=\ord_0 a>0$, then $b(0)\neq0$ by \ref{H4}, $\deg b=2\ell>\deg a$,
and \ref{H1}, \ref{H3} give $b(0)=1$; the first nonzero coefficient
$a_A$ of $a$ is $\pm1$ by \ref{H2}. Since $\Delta(0)=1$, the two
branches are unramified over $x=0$, with expansions
\begin{equation}\label{eq:branches-zero}
  y_0=-a_A\,x^{A}\bigl(1+O(x)\bigr),\qquad
  y_\infty=-a_A^{-1}x^{-A}\bigl(1+O(x)\bigr),
\end{equation}
and substitution into the tame symbol gives $\pm1$ on either branch.

\emph{Points above $x=\infty$.} The simultaneous reciprocal
transformation
\begin{equation}\label{eq:sigma}
  \sigma\colon (x,y)\longmapsto (1/x,\,1/y)
\end{equation}
preserves $P=0$ by \ref{H1}, extends to the total normalization, fixes
$\xi$ (since $\{x^{-1},y^{-1}\}=\{x,y\}$), and transports points above
$\infty$ to points above $0$. In the split (constant square $g$) case
it may permute the two components, both of which have been included in
the computation above. Hence the tame symbols at infinity are torsion
as well.

We conclude that $\xi$ lies, rationally, in the unramified subgroup
\begin{equation}\label{eq:U2}
  U_2(X)=\ker\Bigl(K_2(\Q(X))\otimes\Q\ \longrightarrow\
  \bigoplus_{\mathfrak{p}\ \mathrm{closed}} k(\mathfrak{p})^*\otimes\Q
  \Bigr).
\end{equation}

\subsection{Genus zero}
\label{subsec:genus-zero}

\begin{lemma}\label{lem:genus-zero}
Let $Y/k$ be a smooth projective geometrically integral curve of genus
zero over a number field $k$. Then $U_2(Y)=0$.
\end{lemma}

\begin{proof}
Let $\xi\in U_2(Y)$. Choose a finite extension $k'/k$ with $Y(k')\neq\emptyset$; then
$Y_{k'}\simeq\PP^1_{k'}$. Restriction preserves unramifiedness by
\ref{K5}. By \ref{K2}, the image of $\res(\xi)$ in
$K_2(k'(t))\otimes\Q$ comes from $K_2(k')\otimes\Q$, which vanishes by
\ref{K3}. Restriction is injective rationally by \ref{K4}, so
$\xi=0$.
\end{proof}

If $g$ is nonconstant of degree $\leq2$, Lemma~\ref{lem:genus-zero}
applies directly to $X$ and yields $\xi=0$ in $K_2(\Q(X))\otimes\Q$.

\subsection{Genus one: the reciprocal quotient}
\label{subsec:genus-one}

Suppose $\deg g\in\{3,4\}$, so $X$ has genus one. The involution
$\sigma$ of \eqref{eq:sigma} acts on the normalization
\eqref{eq:normalization} by
\begin{equation}\label{eq:sigma-w}
  \sigma(w)=-x^{-2\ell}\,\frac{h(x)}{h(1/x)}\,w.
\end{equation}
By \ref{H6} there is $\alpha\in\{1,-1\}$ at which $h$ has a simple
zero; \ref{H4} gives $g(\alpha)a(\alpha)\neq0$. At $x=\alpha$ the
ratio $h(1/x)/h(x)$ tends to $-1$, because $h$ vanishes to order one
and the derivative of $x\mapsto1/x$ at $\alpha$ is $-1$. Since
$\alpha^{2\ell}=1$, \eqref{eq:sigma-w} shows that $\sigma$ fixes each
of the two normalized points $(\alpha,\pm\sqrt{g(\alpha)})$. These are
fixed points on $X$ itself, not merely on its singular plane image;
$\sigma$ is not the identity, since $x$ is nonconstant.

The quotient $Y=X/\langle\sigma\rangle$ is a smooth projective
geometrically integral curve over $\Q$. Riemann--Hurwitz for the
degree-two quotient gives
$2g(X)-2=2\bigl(2g(Y)-2\bigr)+R$, i.e.\
$0=4g(Y)-4+R$, where $R\geq2$ is the number of geometric ramification
points (we exhibited two). Since $g(Y)$ is an integer, $R\equiv0\pmod4$;
hence $R\geq4$, so $g(Y)\leq0$, forcing $g(Y)=0$ (and in fact $R=4$).
Let $\nu=N_{\Q(X)/\Q(Y)}(\xi)$.

\begin{lemma}\label{lem:norm}
$\nu\in U_2(Y)$, and $\res(\nu)=2\xi$.
\end{lemma}

\begin{proof}
The second claim is \ref{K4}. For the first, let $\mathfrak{p}$ be a
closed point of $Y$ and $\mathfrak{q}$ a point of $X$ above it with
ramification index $e$. By \ref{K5}, the tame symbol of $\res(\nu)$ at
$\mathfrak{q}$ is the restriction of the tame symbol of $\nu$ at
$\mathfrak{p}$, raised to $e$. The former vanishes rationally since
$\res(\nu)=2\xi$ is unramified. The inclusion
$k(\mathfrak{p})^*\hookrightarrow k(\mathfrak{q})^*$ remains injective
after tensoring with $\Q$, and multiplication by $e$ is invertible
there. Hence the tame symbol of $\nu$ at $\mathfrak{p}$ vanishes
rationally, for every $\mathfrak{p}$.
\end{proof}

By Lemma~\ref{lem:genus-zero}, $U_2(Y)=0$, so $\nu=0$, and
Lemma~\ref{lem:norm} gives $2\xi=0$ in $K_2(\Q(X))\otimes\Q$, i.e.
\begin{equation}\label{eq:xi-zero}
  \xi=0\quad\text{in } K_2(\Q(X))\otimes\Q.
\end{equation}
We stress that this argument uses unramified $K_2$ on the genus-zero
quotient only; it does not assert, and does not need, that
$K_2(\Q(t))\otimes\Q$ vanishes (it does not).

\subsection{Constant \texorpdfstring{$g$}{g}}
\label{subsec:constant-g}

Let $g=c\neq0$ be constant. If $c$ is a rational square, $X$ has two
$\Q$-components, each with function field $\Q(x)$. If $c$ is not a
rational square, the $\Q$-curve $X$ is integral with constant field
$L=\Q(\sqrt{c})$ and function field $L(x)$; geometrically it consists
of two components permuted by $\Gal(L/\Q)$. The tame-symbol
computation of \S\ref{subsec:tame} is valid over $L$ on all
embeddings, and \ref{K2}, \ref{K3} give $\xi=0$ on each required
arithmetic component. We make no assertion about $K_2$ of an arbitrary
real constant field: only the number fields occurring here are used.

In all cases we have reached \eqref{eq:xi-zero} on every arithmetic
component of the total normalization.

\section{The normalized Deninger chain and its complete boundary}
\label{sec:chain}

\subsection{Finite triangulations and continuous primitives}
\label{subsec:triangulation}

On each arithmetic component, \eqref{eq:xi-zero} and \ref{K1} give a
finite identity
\begin{equation}\label{eq:triangulation}
  x\wedgeof y=\sum_j r_j\, u_j\wedgeof(1-u_j),\qquad
  r_j\in\Q,\quad u_j\neq0,1,
\end{equation}
in the rationalized exterior square of the function field: for
nonconstant $g$ the $u_j$ lie in $\Q(X)$; in the nonsquare constant
case they lie in $L(x)$; in the split constant case we choose such an
identity on each $\Q(x)$-component. For each complex component,
evaluate \eqref{eq:triangulation} under its embedding and set
\begin{equation}\label{eq:primitive}
  V=\sum_j r_j\,D(u_j).
\end{equation}
The Bloch--Wigner identity $\dd D(z)=\eta(z,1-z)$, with
\begin{equation*}
  \eta(f,g)=\log|f|\,\dd\!\arg g-\log|g|\,\dd\!\arg f,
\end{equation*}
applied to
\eqref{eq:triangulation} gives $\dd V=\eta(x,y)$ away from a finite
set. Since rational functions on a smooth projective curve are
meromorphic maps to $\PP^1$ and $D$ is continuous on $\PP^1(\C)$, $V$
is a \emph{global continuous} primitive on that component. For
nonconstant $g$, $X(\C)$ is connected and the $u_j$ are defined over
$\Q$, so complex conjugation gives $V(\bar p)=-V(p)$. For nonsquare constant $g$
the chosen $L(x)$-identity, evaluated under both embeddings of $L$,
gives a continuous primitive on each component; no comparison of
additive constants between components is needed.

\subsection{The chain}
\label{subsec:chain-def}

Let $X_\C$ denote the total complex normalization: connected when $g$
is nonconstant, and two copies of $\PP^1_\C$ when $g$ is constant.
With $\ell$ as in \ref{H1}, set
\begin{equation}\label{eq:ABd}
  A(\theta)=e^{-i\ell\theta}a(e^{i\theta}),\qquad
  B(\theta)=e^{-i\ell\theta}b(e^{i\theta}),\qquad
  d(\theta)=B(\theta)^2-4A(\theta)^2.
\end{equation}
By \ref{H1}, $A$ and $B$ are real analytic, real valued and
$2\pi$-periodic, and $d$ agrees with \eqref{eq:d-normalized}. Let
$Z_a,Z_g,Z_h$ be the zero sets of $a,g,h$ on $\T$. They are finite and
pairwise disjoint: at a root of $a$, $\Delta=b^2\neq0$; and
$\gcd(g,h)=1$.

\begin{theorem}[Chain lemma]\label{thm:chain}
Cut $\T$ at $Z_a\cup Z_g\cup Z_h$ and at one auxiliary regular point.
On each open interval with $d>0$, the two roots of
$Ay^2+By+A=0$ are distinct nonzero real reciprocals, neither equal to
$\pm1$; select the unique root with $|y|>1$, lift it to $X_\C$ via
$w=(2ay+b)/h$, and orient by increasing $\theta$. On intervals with
$d<0$ select no path. Let $C$ be the sum of the closures of the
selected lifted intervals. Then $C$ is a finite one-chain whose paths
extend continuously to their endpoints \textup{(}with a square-root
reparametrization at simple ramification endpoints\textup{)}, and,
after cancellation of internal endpoints,
\begin{equation}\label{eq:boundary}
  \partial C\;=\;
  \sum_{\alpha\in Z_g}\varepsilon_\alpha\,[p_\alpha]
  \;+\;
  \sum_{\alpha\in S}
  \varepsilon_\alpha\,\bigl([e_{\alpha,+}]-[e_{\alpha,-}]\bigr),
\end{equation}
with signs $\varepsilon_\alpha\in\{\pm1\}$ depending on orientation and
labels. Here $p_\alpha$ is the unique ramification point of $X_\C$
above $\alpha\in Z_g$, and
$e_{\alpha,\pm}=(\alpha,\pm\sqrt{g(\alpha)})$ are the two normalized
points above $\alpha\in S$. There is no contribution from $Z_a$, from
type-II$^-$ zeros, from even-order type-II$^+$ zeros, or from the
artificial cut. Closed components of $C$ are retained, not discarded.
For constant $g$ the first sum is empty. At every boundary point one
has $y=\pm1$.
\end{theorem}

\begin{proof}
We treat the four local cases; together with the regular intervals
they exhaust all exceptional $x$-values on $\T$, since $0,\infty\notin
\T$.

\emph{Regular points and the artificial cut.} On an interval with
$d>0$ the selected root is unique and real analytic by the implicit
function theorem plus the modulus selection, so incoming and outgoing
paths meet the same point of $X_\C$ and their boundary terms cancel.
On an interval with $d<0$ both roots are conjugate of modulus one and
there is no path on either side. This covers the artificial cut and
also the case with no exceptional points at all, where $C$ is empty or
a closed lift of $\T$. There are no other smooth toric endpoints: on a
$d>0$ interval a real reciprocal root can reach modulus $1$ only by
reaching $\pm1$, which forces $d=0$; on a $d<0$ interval the whole
interval is omitted. Critical values of the $y$-function create no
endpoints.

\emph{A zero $\alpha$ of $a$ of arbitrary order $m\geq1$.} Here
$b(\alpha)\neq0$ and the $x$-map is unramified above $\alpha$. The
implicit function theorem applied to $a(x)(1+y^2)+b(x)y=0$ at $y=0$
gives a holomorphic branch
$y_0(x)=-\bigl(a(x)/b(x)\bigr)\bigl(1+O(a(x)^2)\bigr)$ vanishing to
order $m$; the other branch is $y_\infty=1/y_0$ with a pole of order
$m$ (equivalently, $z=1/y$ satisfies the same implicit equation near
$z=0$). These are two \emph{distinct} points of $X_\C$ above $\alpha$.
On \emph{both} sides of $\alpha$ along $\T$ one has $|y_0|<1$ and
$|y_\infty|>1$, so the selected lift passes through the same pole
point on both sides, in the $z$-chart; it does not join that point to
the separate $y=0$ point. The two boundary terms cancel. Moreover
\begin{equation}\label{eq:log-pole}
  \log|y_\infty(e^{i(\theta_0+\tau)})|=-m\log|\tau|+O(1),
\end{equation}
which is integrable. This covers multiple cyclotomic factors of $a$.

\emph{A zero $\alpha$ of $h$ of order $k\geq1$.} Here
$a(\alpha)g(\alpha)\neq0$. On a small disc choose a holomorphic square
root $w_+(x)$ of $g$ and set $w_-=-w_+$. The two normalized points
$e_+,e_-$ are distinct and carry holomorphic branches
\begin{equation}\label{eq:y-branches}
  y_\pm=\frac{-b\pm h\,w_+}{2a},\qquad
  y_+y_-=1,\qquad y_+(\alpha)=y_-(\alpha)=\varepsilon\in\{\pm1\}.
\end{equation}
The real function $d$ has exact order $2k$ at $\alpha$, so its sign is
the same on both punctured sides. If negative (type II$^-$), there is
no selected path and no boundary. If positive (type II$^+$), both
branches are real of sign $\varepsilon$ for small real
$\tau=\theta-\theta_0$. Take the local holomorphic logarithm $q$ with
$y_+=\varepsilon e^{q}$, $q(0)=0$; then $y_-=\varepsilon e^{-q}$ and
\begin{equation}\label{eq:sinh}
  2\varepsilon\sinh q(\tau)
  =y_+(\tau)-y_-(\tau)
  =\frac{h(x(\tau))\,w_+(x(\tau))}{a(x(\tau))}.
\end{equation}
The right side has exact order $k$ (since $x'(0)=i\alpha\neq0$), and
$\sinh$ has a simple zero at $0$, so
\begin{equation}\label{eq:q-order}
  q(\tau)=\tau^k c(\tau),\qquad c\ \text{real analytic},\quad c(0)\neq0.
\end{equation}
The selected root is $y_+$ exactly when $q>0$ and $y_-$ exactly when
$q<0$. If $k$ is even, the sign of $q$ is the same on both sides, the
same normalized branch continues, and the boundary terms cancel. If
$k$ is odd, the sign changes: the incoming interval ends at one of
$e_+,e_-$ and the outgoing interval starts at the other, contributing a
signed difference $\pm([e_+]-[e_-])$. This proves the exact parity
rule for every $k$, including multiple zeros in genus zero. Also
$\log|y_{\mathrm{big}}|=|q|=O(|\tau|^k)$, so the integral converges
locally.

\emph{A zero $\alpha$ of $g$.} By \ref{H4}, $h(\alpha)a(\alpha)\neq0$,
and $g$ has a simple zero. There is one ramification point $p_\alpha$
above $\alpha$, with local parameter $w$; $x-\alpha$ is $w^2$ times a
nonvanishing analytic factor. The real function $d$ has a simple zero
and changes sign, so exactly one selected arc lies on one side and
none on the other; that arc ends at $p_\alpha$, admits a square-root
reparametrization, and contributes $\pm[p_\alpha]$. There
$y=\varepsilon=-b(\alpha)/(2a(\alpha))\in\{\pm1\}$ and
$\log|y_{\mathrm{big}}|=O(\sqrt{|\tau|})$.

These cases exhaust the exceptional set, proving
\eqref{eq:boundary}.
\end{proof}

\begin{remark}\label{rem:constant-g-counting}
For constant $g=c$, the two complex components have $w=\pm\sqrt{c}$,
and at each regular $x$ with $d>0$ the chain compares \emph{both} $y$-roots and
selects the unique one of modulus $>1$, irrespective of component.
Each root in Jensen's sum below is counted once, so there is no extra
factor of two. At an odd type-II$^+$ root the selected component can
change; its two ends are distinct points of the disjoint union,
exactly as in the parity case above. At a root of $a$ the same pole
component is selected on both sides. There are no type-I points. If
$c$ is nonsquare, the $L(x)$-triangulation is evaluated under both
embeddings of $L$; omitting either embedding would be incorrect.
\end{remark}

\subsection{The Jensen integral}
\label{subsec:jensen}

Integrating the one-variable Jensen formula in $y$ over $x\in\T$
gives
\begin{equation}\label{eq:jensen}
  \mm(P)-\mm(a)=\frac{1}{2\pi}\int_0^{2\pi}
  \bigl(\log^+|y_1|+\log^+|y_2|\bigr)\,\dd\theta,
\end{equation}
where $y_1y_2=1$. The summand is $\log|y_{\mathrm{big}}|$ when $d>0$
and $0$ when $d<0$; the finite exceptional set has measure zero, and
the local estimates \eqref{eq:log-pole}, \eqref{eq:q-order} and the
square-root bound at $Z_g$ prove absolute integrability. On $C$ one
has $|x|=1$, hence $\eta(x,y)=-\log|y|\,\dd\theta$. By \ref{H2},
$\mm(a)=0$, so
\begin{equation}\label{eq:chain-integral}
  2\pi\,\mm(P)=-\int_C \eta(x,y).
\end{equation}
Now split every interval of $C$ also at the finite exceptional set of
the functions $u_j$ in \eqref{eq:triangulation}. On each truncated
open segment $\dd V=\eta$, so the fundamental theorem applies; by the
continuity of $V$ and the integrability just proved, the cutoffs may
shrink to the cuts. Internal cut values cancel, because each cut is
the same point on the same normalized branch from both sides. Hence
\begin{equation}\label{eq:ftc}
  \int_C\eta(x,y)\;=\;
  \sum_{p}\operatorname{coeff}_p(\partial C)\,V(p).
\end{equation}
In particular any closed component of $C$ contributes $0$, since it
possesses the global single-valued continuous primitive $V$. No Stokes
assertion across a singular plane curve or a non-integrable pole has
been used.

\section{Specialization and multiquadratic Bloch-group descent}
\label{sec:descent}

\subsection{Vanishing of the type-I values}
\label{subsec:type-I}

Suppose first that $g$ is nonconstant, and let
$\iota\colon(x,w)\mapsto(x,-w)$ on $X$, so $y\circ\iota=1/y$. On the
complement of a finite set,
\begin{equation}\label{eq:iota-sum}
  \dd\bigl(V+V\circ\iota\bigr)=\eta(x,y)+\eta(x,1/y)=0.
\end{equation}
The complement of finitely many points in the connected compact
Riemann surface $X(\C)$ is connected, so $V+V\circ\iota$ is a single
constant, extended to all of $X$ by continuity. Since the $u_j$ in
\eqref{eq:primitive} are defined over $\Q$, complex conjugation $c$
satisfies $V\circ c=-V$; it commutes with $\iota$. Hence the constant
is its own negative, and therefore zero. Every point $p_\alpha$ in the
first sum of \eqref{eq:boundary} is fixed by $\iota$, so
\begin{equation}\label{eq:type-I-vanishing}
  V(p_\alpha)=0.
\end{equation}
Note precisely what vanishes: the \emph{value} of the primitive at the
type-I endpoint, not the type-I boundary coefficient itself; and no
multiquadratic field hypothesis is used at these points. In the
constant-$g$ case the first sum of \eqref{eq:boundary} is empty, so
this step is vacuous there.

\subsection{Specialization at the surviving endpoints}
\label{subsec:specialization}

Let $e=e_{\alpha,+}$ or $e_{\alpha,-}$ with $\alpha\in S$. At $e$, $x$
and $y$ are units and $y(e)=\pm1$; the residue field $k(e)$ is
generated by the normalization coordinates $(\alpha,\pm\sqrt{g(\alpha)})$
(not merely the plane coordinates) and embeds in $K_\alpha$ by
\ref{H7}. In the nonsquare constant case it is
$\Q(\alpha,\pm\sqrt{c})$, which contains the embedded constant field
$L$.

We specialize the single finite identity \eqref{eq:triangulation} at
$e$. Choose a uniformizer $t$ at $e$ and consider the leading-unit
map
\begin{equation}\label{eq:leading-unit}
  \ac(f)=\bigl(f/t^{\ord_e f}\bigr)(e)\ \in\ k(e)^*,
\end{equation}
a multiplicative map. Apply its exterior square to
\eqref{eq:triangulation}. For each term $u$ there are four
possibilities: if $u(e)\notin\{0,1,\infty\}$ one obtains
$u(e)\wedgeof(1-u(e))$; if $u$ tends to $0$, then $\ac(1-u)=1$; if
$u$ tends to $1$, then $\ac(u)=1$; if $u$ has a pole, then
$\ac(1-u)=-\ac(u)$, whose wedge with $\ac(u)$ vanishes rationally.
Thus, defining $\beta_e$ by evaluating the chosen finite representative
$\sum_j r_j[u_j]$ at $e$ and omitting values $0,1,\infty$, one gets
\begin{equation}\label{eq:specialized-cycle}
  \delta\beta_e=x(e)\wedgeof y(e)=0,
\end{equation}
since $y(e)=\pm1$ is torsion in $k(e)^*$ and the exterior square is
rationalized. This argument uses only the second factor.
Hence $\beta_e\in B(k(e))_\Q\subseteq B(K_\alpha)_\Q$, and continuity
of $V$ and $D$ gives $V(e)=D(\beta_e)$ in the chosen embedding. This
is a computation with one chosen finite identity
\eqref{eq:triangulation}; we do not claim a canonical specialization
map on arbitrary pre-Bloch classes, and none is needed.

Combining \eqref{eq:boundary}, \eqref{eq:chain-integral},
\eqref{eq:ftc}, \eqref{eq:type-I-vanishing} and
\eqref{eq:specialized-cycle} (in both the constant and nonconstant
cases) yields
\begin{equation}\label{eq:m-as-D}
  \mm(P)\;=\;-\frac{1}{2\pi}\sum_{\alpha\in S}
  \varepsilon_\alpha\,
  \bigl[D(\beta_{\alpha,+})-D(\beta_{\alpha,-})\bigr],
\end{equation}
where every $\beta_{\alpha,\pm}$ is a Bloch cycle over the stipulated
field $K_\alpha$. If $S$ is empty, \eqref{eq:m-as-D} says
$\mm(P)=0$.

\subsection{The multiquadratic projector}
\label{subsec:projector}

Let $K/\Q$ be one of the fields $K_\alpha$, with
$G=\Gal(K/\Q)$ an elementary abelian $2$-group. For each character
$\chi\colon G\to\{\pm1\}$ the idempotent
\begin{equation}\label{eq:idempotent}
  e_\chi=\frac{1}{|G|}\sum_{\sigma\in G}\chi(\sigma)\,\sigma
\end{equation}
has rational coefficients, and $\sum_\chi e_\chi=1$. Take
$\beta\in B(K)_\Q$ and decompose
\begin{equation}\label{eq:decompose}
  \beta=\sum_\chi e_\chi\beta
\end{equation}
\emph{in the group} $B(K)_\Q$, before applying any regulator. The
trivial-character component is $G$-invariant, hence descends by
\ref{B2} to $B(\Q)_\Q=0$ by \ref{B1}. For nontrivial $\chi$,
$e_\chi\beta$ is invariant under $H=\ker\chi$, hence by \ref{B2} is
the restriction of an element $\beta_\chi\in B(F_\chi)_\Q$, where
$F_\chi=K^H$ is quadratic. If $F_\chi$ is real quadratic, \ref{B1}
gives $B(F_\chi)_\Q=0$ since $r_2(F_\chi)=0$. The surviving $F_\chi$
are imaginary quadratic, and applying the regulator at the fixed
embedding of $K$ together with \ref{B3} on each subfield gives
\begin{equation}\label{eq:descent}
  D(\beta)\ \in\
  \sum_{\substack{F\subseteq K\\ F\ \text{imaginary quadratic}}}
  \Q\cdot \pi\,L'(\chi_F,-1).
\end{equation}

Here \eqref{eq:decompose} is an identity of rational Galois modules.
Any linear relations among the resulting real numbers leave the span
statement unchanged.

To check the normalization, write $-f$ for the discriminant of $F$.
The regulator line of \cite[Theorem~A]{BRV} is
\begin{equation}\label{eq:BRV-line}
 \Q\cdot\frac{f^{3/2}\zeta_F(2)}{\pi^2}
 =\Q\cdot\frac{f^{3/2}}{6}L(\chi_F,2)
 =\Q\cdot\pi d_F .
\end{equation}
We used $\zeta_F(2)=\zeta(2)L(\chi_F,2)$ and
\eqref{eq:fe-dirichlet}. Changing the embedding changes the sign of
the regulator and preserves the rational line.

\subsection{Conclusion of the general theorem}

Insert \eqref{eq:descent} into \eqref{eq:m-as-D}. Division by $2\pi$
leaves rational coefficients in front of the values $L'(\chi_F,-1)$
indexed by $\mathcal{F}$ (Definition~\ref{def:S}). This proves
Theorem~\ref{thm:A}. \qed

\begin{remark}\label{rem:scope-A}
Theorem~\ref{thm:A} is an existence argument for
\eqref{eq:triangulation} and for the rational coefficients in
\eqref{eq:thmA}. It supplies neither an efficient triangulation
algorithm nor a height bound that would certify a coefficient from
decimal data, and it does not reduce all Mahler measures to Dirichlet
decimal data. A non-exact symbol may retain closed regulator periods.
\end{remark}

\appendix
\section{An oriented segment at conductor 43}
\label{app:43}

Take the polynomial $P=a(x)(y^2+1)+b(x)y$ from
\cite[Example~2.8 and Table~2]{HMR}, with
\[
\begin{aligned}
 a(x)&=(x+1)(x^7+1)=(x+1)^2\Phi_{14}(x),\\
 b(x)&=2x^8+2x^7-39x^6-16x^5+110x^4-16x^3-39x^2+2x+2.
\end{aligned}
\]
The qualitative conclusion $\mm(P)\in\Q_{>0}d_{43}$ lies within
Vandervelde's framework \cite[Theorem~7 and Corollary~10]{Vandervelde}.
The edge polynomials are cyclotomic products, and the only toric
point is $(1,-1)$, as the calculation below shows. In coordinates
$x-1$ and $y+1$ the tangent cone there has equation
$(y+1)^2+43(x-1)^2=0$. We spell out the normalization and the orientation
to illustrate the sign and multiplicity in \eqref{eq:m-as-D}.

Set $r=i\sqrt{43}$ with $\sqrt{43}>0$, and put
\[
 \begin{aligned}
 g(x)&=-(39x^2+94x+39),& h(x)&=x(x-1)q(x),\\
 q(x)&=2x^4+x^3-10x^2+x+2.
 \end{aligned}
\]
One checks $b+2a=q^2$, $b-2a=g\,x^2(x-1)^2$ and
$\gcd(a,b)=\gcd(g,h)=1$. Thus $\Delta=gh^2$, with $g$ squarefree.
The conic $w^2=g(x)$ has the parametrization
\begin{equation}\label{eq:X}
 \begin{gathered}
 X(s)=-\frac{s^2+4s+43}{s^2-4s+43},\qquad W(s)=-4\,\frac{s^2-43}{s^2-4s+43},\\
 Y(s)=-\frac{N(s)}{s^2 H(s)},\qquad H(s)=s^6+77s^4+1827s^2+12943,\\
 N(s)=7s^6+1827s^4+142373s^2+3418801.
 \end{gathered}
\end{equation}
Direct substitution gives $W^2=g(X)$ and $2a(X)Y=-b(X)+h(X)W$.
The inverse on a dense open set is $s=2+(w-4)/(x+1)$. The parameter
therefore identifies the smooth projective normalization with
$\PP^1_\Q$. At $X=0,\infty$ the function $Y$ has residue $-1$, and at
a zero or pole of $Y$ the value of $X$ is a root of unity. Thus the
tame calculation and Lemma~\ref{lem:genus-zero} give a triangulation
over $\Q(s)$.

The large-root chain is the oriented segment
\[
 \Gamma:\quad s=iv,\qquad -\sqrt{43}\le v\le\sqrt{43},
\]
traversed by increasing $v$. Indeed, $|X(iv)|=1$ and
\[
 \frac{1}{X(iv)}\frac{\dd X(iv)}{\dd v}
 =\frac{8i(43+v^2)}{(43-v^2)^2+16v^2}.
\]
A continuous argument $t(v)=\pi+2\arctan(4v/(43-v^2))$ on the
open segment increases from $0$ to $2\pi$. Thus the degree of the
projection of this path to the circle is one.

For $x=e^{it}$ put $u=2\cos t$, $C=39u+94$, $Q=2u^2+u-14$,
$A=a(x)/x^4$ and $B=b(x)/x^4$. Then
\[
 C\ge16,\quad Q+4=(u-2)(2u+5)\le0,\quad
 B+2A=Q^2,\quad B-2A=(2-u)C.
\]
In particular $B>2|A|$ for $0<t<2\pi$. At $t=0$ the repeated
root is $-1$. To check the sheet, take $w=-i e^{it/2}\sqrt C$.
Its inverse parameter is
\[
 s=\frac{-43i\cos(t/2)}
 {2\sin(t/2)+\sqrt{4+39\cos^2(t/2)}} .
\]
This expression extends through $t=\pi$ and traces $\Gamma$ from $-r$
to $r$. As $h(x)w/x^4=2\sin(t/2)Q\sqrt C<0$ in the interior, we
obtain $Y=(-B-\sqrt{B^2-4A^2})/(2A)$ wherever $A\ne0$. This is
precisely the root of modulus greater than one.

The double pole at $s=0$ and six simple poles above the roots of
$\Phi_{14}$ lie in the interior. The two adjacent arcs at each pole
meet on the same branch, so \eqref{eq:log-pole} gives integrability and
there is no boundary there. The endpoints are distinct,
\[
 (X(\pm r),W(\pm r),Y(\pm r))=(1,\pm2r,-1),
 \qquad \partial\Gamma=[r]-[-r].
\]
For the primitive $V$ of \eqref{eq:primitive}, conjugation gives
$V(-r)=-V(r)$. It follows from \eqref{eq:chain-integral} and
\eqref{eq:ftc} that
\[
 \mm(P)=-\frac{V(r)-V(-r)}{2\pi}=-\frac{D(\beta_r)}{\pi},
 \qquad\beta_r\in B\bigl(\Q(\sqrt{-43})\bigr)_\Q.
\]
Here we used \eqref{eq:specialized-cycle} at $s=r$. The rank-one
regulator line gives a rational multiple of $d_{43}$. The Jensen
integrand is strictly positive off the endpoints and poles, and
$d_{43}>0$ by \eqref{eq:fe-dirichlet} and the Euler product.
This proves positivity. The exact multiplier is a separate assertion
treated in \cite{eight}.

\paragraph{Source and disclosure.}
The \href{https://github.com/huiminZheng-collab/hmr-conjecture-2-5-proof-draft/tree/f9a27b2419bc248589d4b04c579b5c6ae06b8975}{archived text and algebra checks}
include a PARI/GP verification of the conductor-$43$ identities.
This manuscript was primarily generated with AI. At submission no part
of the proof has been checked and understood by a human. The draft has
not undergone external peer review.

\end{document}